\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,left=26mm,right=26mm,top=27mm,bottom=25mm]{geometry}
\usepackage{array,float}
\usepackage[section]{placeins}
\usepackage{microtype,booktabs,graphicx,xcolor,titlesec,fancyhdr,caption}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\definecolor{accent}{HTML}{1F3A68}
\hypersetup{pdftitle={What a flux hides: the zeros of the zeta function as blind frequencies, and where they go},pdfauthor={Pedro Caceres}}
\titleformat{\section}{\sffamily\bfseries\large\color{accent}}{\thesection.}{0.5em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize}{\thesubsection.}{0.5em}{}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}

\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\footnotesize\color{accent}THE DISCRETIZATION OF REALITY \,$\cdot$\, PART XIII \hfill PREPRINT \,$\cdot$\, 3 January 2027}\\[-6pt]
\noindent{\color{accent}\rule{\textwidth}{1.2pt}}
\vspace{4pt}

{\raggedright\sffamily\bfseries\LARGE What a flux hides: the zeros of the zeta function as blind frequencies, and where they go\par}
\vspace{9pt}
\noindent{\sffamily\bfseries Pedro Caceres}\\[2pt]
{\small Universidad Europea de Valencia, Valencia, Spain\\
\href{mailto:pedrojesus.caceres@universidadeuropea.es}{pedrojesus.caceres@universidadeuropea.es} \,$\cdot$\, ORCID \href{https://orcid.org/0000-0002-6540-8993}{0000-0002-6540-8993} \,$\cdot$\, \href{https://pedrocaceres.ai}{pedrocaceres.ai}}
\vspace{8pt}

\noindent\colorbox{accent!6}{\parbox{\dimexpr\textwidth-2\fboxsep}{\small\textbf{\sffamily Abstract.}
A uniform flux replaces a continuum of energies by equally spaced levels. We measure what this discretization hides. The error of the sum over the levels, seen in the logarithm of the field, is the response multiplied by $\zeta(\frac12+it)$. At the zeros of the zeta function the levels and the continuum give the same result. This is a formula of M\"untz, and Sierra used the same identity in December 2026 for quantum detectors that are dark at the zeros. We then let the field vary in space. The levels split, $\zeta$ is replaced by the spectral zeta function of the field, and its zeros leave the line $\operatorname{Re}s=\frac12$. To second order the displacement is the sum over the modes of the field of a universal function of $x=|q|^2/(4\pi k)$, with $q$ the wave vector and $k$ the flux. It agrees with the levels computed directly for $k=3,5,8$. Slow fields do not move the zeros: the displacement vanishes as $x$, with a coefficient that contains $\zeta(\rho-1)$. For the five values of $x$ between $0.1$ and $3$ that we tested, the first $135$ zeros all move to the right. We relate this to the sign of $\operatorname{Re}\zeta'(\rho)$, which is positive exactly when the law of Gram holds for that zero. This was checked for $5000$ zeros, with $362$ failures, the first at zero $127$.

}}

\section{The question}
The parts of this series ask what is lost when a continuum is replaced by something finite. Here the discretization is made by nature. A charged particle in a magnetic flux has discrete levels in place of a continuum of energies. We ask which responses cannot tell the levels from the continuum, and what happens to them when the field is not uniform.

\paragraph{What is known.} The identity behind Section~\ref{sec:uniform} is the formula of M\"untz \cite{Titchmarsh,Albeverio}. Herichi and Lapidus study the operator that multiplies by $\zeta$ on a vertical line. It is invertible if and only if $\zeta$ has no zeros there \cite{Herichi}. Sierra and Townsend relate Landau levels to the fluctuations of the number of zeros \cite{SierraTownsend}. In a preprint of 24 December 2026 Sierra proposes quantum detectors whose response vanishes at the zeros \cite{Sierra}. His detector is $(1+e^x)^{-1}=\sum_n(-1)^{n-1}e^{-nx}$, and its amplitude contains $\zeta(\frac12+it)$ by the same Mellin identity. The reading of the zeros as points of no response is therefore his as well. The two works differ in what is discrete and in what is deformed. His Hamiltonian is $\frac12(xp+px)$, with a continuous spectrum, realized in the lowest Landau level, and the arithmetic is in the detector. Here the sum over $m$ is the sum over the Landau levels, and what vanishes is the difference between that sum and the continuum. He deforms the primes in a way that multiplies $\zeta$ by a factor without zeros, and the dark points stay. Here the levels are deformed, and the zeros move. Zeros of zeta functions of deformed lattices near $\zeta$ are studied in \cite{Travenec}. The mean of $\zeta'(\rho)$ over the zeros is real and positive, a conjecture of Shanks that is now a theorem \cite{Hughes}. We found no work on the displacement of the zeros by a field that is not uniform. The search was done with a web search engine and is not systematic.

\section{A uniform flux}\label{sec:uniform}
Let $D$ be the operator of one chirality of a fermion on the unit torus with $k\ge1$ units of flux, as in Part~VIII \cite{PartVIII}. The levels of $D^\dagger D$ different from zero are $4\pi km$, $m=1,2,\dots$, each with multiplicity $k$. Let $f$ be the response of one level. If it depends on the ratio of the level to a fixed scale, the total response per unit of degeneracy is $\sum_mf(mx)$, with $x$ proportional to the strength of the field. The continuum gives $\frac1x\int_0^\infty f$. The error of the discretization is
\begin{equation}\label{eq:E}
\mathcal E(x)=\sum_{m\ge1}f(mx)-\frac1x\int_0^\infty f(y)\,dy .
\end{equation}

\begin{theorem}[M\"untz]\label{thm:uniform}
Let $f\in C_c^\infty(0,\infty)$ and $\hat f(s)=\int_0^\infty f(x)x^{s-1}dx$. For $0<\operatorname{Re}s<1$,
\[
\int_0^\infty\mathcal E(x)\,x^{s-1}\,dx=\zeta(s)\,\hat f(s) .
\]
\end{theorem}
\begin{proof}
For $c>1$, $\sum_mf(mx)=\frac1{2\pi i}\int_{\operatorname{Re}s=c}\zeta(s)\hat f(s)x^{-s}ds$. The function $\hat f$ decreases faster than any power on vertical lines and $\zeta$ grows at most as a power. Moving the line to $0<\operatorname{Re}s<1$ leaves the residue at $s=1$, which is $\hat f(1)/x$, the second term of \eqref{eq:E}.
\end{proof}

On $\operatorname{Re}s=\frac12$ put $u=\log x$. The transform is then the Fourier transform of $e^{u/2}f(e^u)$, and a frequency $t$ of the response enters the error with the factor $\zeta(\frac12+it)$. At an ordinate $\gamma$ of a zero the factor is $0$: \emph{a response that oscillates as $x^{-i\gamma}$ in the strength of the field does not show that the levels are discrete.} The result is the same for every $k$ and for any system with equally spaced levels.

Figure~\ref{fig:one} tests this with levels that were computed and not assumed. They come from the band of Part~VIII with $k=3$ and $60$ momenta, and agree with $1,2,3,\dots$ within $10^{-12}$. The measured factor agrees with $|\zeta(\frac12+it)|$ within $1.3\times10^{-3}$, and its minima lie at $14.14$, $21.02$, $25.02$, $30.42$, $32.94$, the ordinates of the first zeros on the grid of $0.02$ that was used. For $t<100$ the factor is below $0.1$ for $3.4\%$ of the frequencies. To recover the response from the error one divides by $\zeta$, and the noise near a zero grows without limit.

\begin{figure}[ht]\centering
\includegraphics[width=.95\textwidth]{p13_fig1.png}
\caption{The factor by which the discretization multiplies each frequency of the response, measured from $100$ computed levels, and $|\zeta(\frac12+it)|$.}\label{fig:one}
\end{figure}

\section{A flux that is not uniform}\label{sec:nonuniform}
Let the field strength be $B(r)=2\pi k\,(1+\delta(r))$ with $\delta=\sum_{q\neq0}\delta_qe^{iq\cdot r}$, $q\in2\pi\Z^2$, and $\epsilon^2=\int\delta^2=\sum_q|\delta_q|^2$. The flux is still $k$ and $D^\dagger D$ still has $k$ zero modes. Let $\lambda$ be its other levels and
\[
Z(s)=\frac1k\sum_\lambda\Bigl(\frac\lambda{4\pi k}\Bigr)^{-s}\qquad(\operatorname{Re}s>1) .
\]
The trace of $e^{-\tau D^\dagger D}$ has an expansion in $\tau^{-1},1,\tau,\dots$ for small $\tau$, with a first coefficient that depends only on the area. Hence $Z$ continues to the plane with a single pole, at $s=1$ and with residue $1$. The proof of Theorem~\ref{thm:uniform} applies with $Z$ in place of $\zeta$, since $Z$ also grows at most as a power on vertical lines. The frequencies that the discretization hides are now the zeros of $Z$ on the line.

\begin{proposition}\label{prop:first}
To first order in $\delta$, the $k$ levels near $4\pi km$ are $4\pi k\,(m+d)$, with $d$ the eigenvalues of the matrix
\[
\sum_q\delta_q\,e^{-x_q/2}L^{(1)}_{m-1}(x_q)\,T_q,\qquad x_q=\frac{|q|^2}{4\pi k} .
\]
$L^{(1)}$ are Laguerre polynomials, and $T_q$ are the unitary $k\times k$ matrices by which $e^{iq\cdot r}$ acts on the centres of the orbits.
\end{proposition}
\begin{proof}
Write $D_0=\sqrt{4\pi k}\,a$ with $[a,a^\dagger]=1$. The field is $D=e^\varphi D_0e^{-\varphi}$ with $-\Delta\varphi=2\pi k\,\delta$ up to the sign convention, so $|\delta_q|=2x_q|\varphi_q|$. To first order
\[
\frac{D^\dagger D}{4\pi k}=N-(N\varphi+\varphi N-2a^\dagger\varphi a),\qquad N=a^\dagger a .
\]
In the level $m$ the operator $e^{iq\cdot r}$ is $e^{-x/2}L_m(x)\,T_q$. Up to the same sign, the block of the perturbation is therefore
\[ 2m\sum_q\varphi_q\,e^{-x_q/2}\,(L_{m-1}-L_m)(x_q)\,T_q, \]
and $m(L_{m-1}-L_m)=x\,L^{(1)}_{m-1}$.
\end{proof}

For a small wave vector $L^{(1)}_{m-1}(0)=m$, and each level follows the local strength of the field.

\begin{theorem}\label{thm:second}
Let the modes $q$ of $\delta$ be different from each other modulo $2\pi k$, and none of them zero modulo $2\pi k$. To second order in $\delta$
\begin{equation}\label{eq:second}
Z(s)=\zeta(s)+\sum_q|\delta_q|^2\,F(x_q,s),\qquad
F(x,s)=\sum_{m\ge1}\Bigl[\frac{s(s+1)}2\,\frac{V_m(x)}{m^{s+2}}-s\,\frac{C_m(x)}{m^{s+1}}\Bigr],
\end{equation}
with $V_m=e^{-x}\bigl[L^{(1)}_{m-1}(x)\bigr]^2$ and
\[
C_m=\frac1{4x^2}\Bigl[x+\sum_{m'\neq m}\frac{S_{m'm}^2}{m-m'}\Bigr],\qquad
S_{m'm}=(m+m')R_{m'm}-2\sqrt{mm'}\,R_{m'-1,m-1},
\]
where $R$ is the matrix of $e^{\sqrt x(a^\dagger-a)}$ in the basis of the levels. A simple zero $\rho$ of $\zeta$ moves to
\begin{equation}\label{eq:shift}
\rho-\frac1{\zeta'(\rho)}\sum_q|\delta_q|^2F(x_q,\rho) .
\end{equation}
\end{theorem}
\begin{proof}
Let $m+d_a$ be the levels of the group $m$. Then
\[ \sum_a(m+d_a)^{-s}=km^{-s}-s\,m^{-s-1}\sum_ad_a+\frac{s(s+1)}2\,m^{-s-2}\sum_ad_a^2+\dots \]
The matrices satisfy $\operatorname{Tr}T_q=0$ if $q\not\equiv0$, and $\operatorname{Tr}T_qT_{q'}=0$ if $q+q'\not\equiv0$ modulo $2\pi k$. By the hypothesis the first order of $\sum d_a$ vanishes, and $\frac1k\sum d_a^2=\sum_q|\delta_q|^2V_m(x_q)$ by Proposition~\ref{prop:first}. The second order of $\frac1k\sum d_a$ is the trace of the perturbation of second order in the group, which is $\varphi$-quadratic and equals $x_q|\varphi_q|^2$ for each $q$, and of the terms $|\langle m'|\cdot|m\rangle|^2/(m-m')$ of the perturbation of first order between groups, whose matrix element is $S_{m'm}$ times a unitary matrix. With $|\varphi_q|^2=|\delta_q|^2/4x_q^2$ this is $C_m$. The displacement is the first step of the method of Newton.
\end{proof}

$V_m$ grows as $\sqrt m$ with an oscillation, so its series converges for $\operatorname{Re}s=\frac12$. $C_m$ oscillates with a bounded size in the computations, with root mean square $0.11$ for $x=1$ and $m$ from $50$ to $900$. This was not proved. The sums were computed with a smooth end at $900$ to $2600$ groups. The expansion is used for each zero separately. It is not uniform in $\gamma$: its terms grow as $(\gamma\epsilon)^2$.

\paragraph{Test.} The levels were also computed by diagonalization of $D^\dagger D$ in a basis of Landau levels, and for $k=3$ the first ones were checked against the band of Part~VIII, with five equal digits. Table~\ref{tab:test} compares the zeros of $Z$ from these levels with \eqref{eq:shift}. For $k=2$ the hypothesis fails, since $q\equiv-q$, and so do the formulas, by a factor $2$ in $V_m$. Three random fields with six pairs of modes and $k=7$ were also tested at $\epsilon=0.002$, for the zeros $1$, $5$ and $20$. The real parts of the displacements from the levels and from \eqref{eq:shift} agree within $0.2\%$.

\begin{table}[ht]\centering\small
\caption{Zeros of $Z$ computed from the levels, and from \eqref{eq:shift}. The field has the modes $\pm(1,0)$, $\pm(0,1)$, $\pm(1,1)$.}\label{tab:test}
\begin{tabular}{@{}rr@{\quad}ll@{\quad}ll@{}}\toprule
 & & \multicolumn{2}{c}{first zero, $0.5+14.1347i$} & \multicolumn{2}{c}{third zero, $0.5+25.0109i$}\\
$k$ & $\epsilon$ & levels & second order & levels & second order\\\midrule
$3$ & $0.02$ & $0.5113+14.1323i$ & $0.5114+14.1324i$ & $0.5230+25.0035i$ & $0.5230+25.0040i$\\
$3$ & $0.04$ & $0.5453+14.1243i$ & $0.5454+14.1255i$ & $0.5929+24.9783i$ & $0.5920+24.9833i$\\
$5$ & $0.02$ & $0.5152+14.1334i$ & $0.5151+14.1336i$ & $0.5382+25.0049i$ & $0.5380+25.0055i$\\
$5$ & $0.04$ & $0.5613+14.1286i$ & $0.5606+14.1301i$ & $0.6561+24.9825i$ & $0.6519+24.9894i$\\
$8$ & $0.02$ & $0.5151+14.1347i$ & $0.5151+14.1348i$ & $0.5454+25.0083i$ & $0.5450+25.0092i$\\
$8$ & $0.04$ & $0.5613+14.1336i$ & $0.5603+14.1352i$ & $0.6867+24.9948i$ & $0.6800+25.0044i$\\
\bottomrule
\end{tabular}
\end{table}

Before the first run we had written that the zeros would move by $O(\epsilon^2)$ and leave the line. Both held. A field that is irregular by $4\%$ moves the first zero by $0.05$ to $0.06$. The minima of $|Z(\frac12+it)|$ are then no longer zero (Figure~\ref{fig:two}): the irregularity makes the discretization visible at the frequencies where it was hidden.

\begin{figure}[ht]\centering
\includegraphics[width=.95\textwidth]{p13_fig2.png}
\caption{Left: $|Z(\frac12+it)|$ for $k=3$ and a field that is irregular by $0$, $4$ and $8\%$. Right: the first eight zeros of $Z$ for $\epsilon=0$ (squares) and $0.02$, $0.04$, $0.06$, $0.08$.}\label{fig:two}
\end{figure}

\section{Slow fields}\label{sec:slow}
If $\delta$ varies over lengths much larger than the magnetic length, each region has equally spaced levels with its own spacing. Then $Z(s)\approx\zeta(s)\int(1+\delta)^{1-s}dr$, and the zeros do not move. The first correction can be read from Theorem~\ref{thm:second}.

\begin{proposition}\label{prop:slow}
For each $m$, $V_m=m^2-m^3x+O(x^2)$ and $C_m=m-\frac32m^2x+O(x^2)$. Inserted term by term, with the sums continued analytically,
\begin{equation}\label{eq:slow}
F(x,s)=\frac{s(s-1)}2\,\zeta(s)-\frac{s(s-2)}2\,x\,\zeta(s-1)+O(x^2) ,
\end{equation}
and a zero moves by $\epsilon^2x\,\dfrac{\rho(\rho-2)\,\zeta(\rho-1)}{2\,\zeta'(\rho)}$ for a field of one wavelength.
\end{proposition}
\begin{proof}
The first expansion is that of $L^{(1)}_{m-1}$, with $L^{(1)}_{m-1}(x)=m-\frac{m(m-1)}2x+\dots$. For the second, $S_{m'm}^2=O(x^{|m-m'|})$, so only $|m-m'|\le3$ contributes to $4x^2C_m$ up to $x^3$. The coefficients up to $x^3$ are polynomials in $m$ of degree at most $5$. Their sum was evaluated exactly for $m=1,\dots,8$, which fixes them, and is $4mx^2-6m^2x^3$. Then $\sum V_mm^{-s-2}=\zeta(s)-x\zeta(s-1)$, $\sum C_mm^{-s-1}=\zeta(s)-\frac32x\zeta(s-1)$, and $\zeta(\rho)=0$.
\end{proof}

The exchange of the expansion in $x$ with the sum over $m$ is not proved, since the expansion fails for $m\gtrsim1/x$. Table~\ref{tab:slow} supports the result. For large $\gamma$ the functional equation gives the displacement
\begin{equation}\label{eq:slowlarge}
\epsilon^2x\,\frac{\gamma^3}{4\pi}\,\overline{\Bigl(\frac{\zeta(\frac32+i\gamma)}{\zeta'(\rho)}\Bigr)}\,\bigl(1+O(1/\gamma)\bigr) .
\end{equation}

\begin{table}[ht]\centering\small
\caption{Real part of the displacement over $\epsilon^2$: sum \eqref{eq:second} and law for slow fields.}\label{tab:slow}
\begin{tabular}{@{}r@{\quad}rr@{\quad}rr@{\quad}rr@{}}\toprule
 & \multicolumn{2}{c}{first zero} & \multicolumn{2}{c}{second zero} & \multicolumn{2}{c}{third zero}\\
$x$ & sum & law & sum & law & sum & law\\\midrule
$0.02$ & $2.99$ & $3.06$ & $8.34$ & $8.66$ & $12.81$ & $13.33$\\
$0.05$ & $7.11$ & $7.65$ & $19.75$ & $21.66$ & $30.17$ & $33.33$\\
$0.10$ & $13.47$ & $15.30$ & $36.00$ & $43.32$ & $54.59$ & $66.66$\\
$0.20$ & $23.51$ & $30.60$ & $59.74$ & $86.63$ & $89.21$ & $133.32$\\
\bottomrule
\end{tabular}
\end{table}

For fast fields, $x\gg1$, the displacement also vanishes, because an orbit averages the field. For the first zero it is largest near $x=0.7$ (Figure~\ref{fig:three}, left), where the wavelength is $2.1$ times $\sqrt{2\pi/B}$.

\section{The side to which the zeros move}\label{sec:side}
In the first computation, with $100$ zeros and seven fields, every zero moved to the right. This was not expected. For large $\gamma$ the displacement is
\[
\frac{\epsilon^2\gamma^2}{2\,\zeta'(\rho)}\sum_mV_m(x)\,m^{-\rho-2}
\]
up to terms of relative order $1/\gamma$. If the first group of levels dominates the sum, the side is the sign of $\operatorname{Re}\zeta'(\rho)$. Equation \eqref{eq:slowlarge} gives the same for slow fields, up to the phase of $\zeta(\frac32+i\gamma)$.

\begin{proposition}\label{prop:gram}
Let the first $n$ zeros be simple and on the line $\operatorname{Re}s=\frac12$, and let $\vartheta$ be the theta function of Riemann and Siegel. Then $\operatorname{Re}\zeta'(\rho_n)>0$ if and only if $\vartheta(\gamma_n)$ lies in $((n-2)\pi,(n-1)\pi)$ modulo $2\pi$.
\end{proposition}
\begin{proof}
$Z_H(t)=e^{i\vartheta(t)}\zeta(\frac12+it)$ is real. At a zero $\zeta'(\rho)=-ie^{-i\vartheta(\gamma)}Z_H'(\gamma)$, so $\operatorname{Re}\zeta'(\rho)=-\sin\vartheta(\gamma)\,Z_H'(\gamma)$. $Z_H$ is negative before the first zero and changes sign at each one, so $Z_H'(\gamma_n)$ has the sign $(-1)^{n-1}$.
\end{proof}

The points where $\vartheta=j\pi$ are the points of Gram. The condition says that the zero number $n$ lies in its own interval between two of them, which is the law of Gram for that zero. Shanks observed the relation between the argument of $\zeta'(\rho)$ and this law \cite{Hughes}. The law is known to fail for the first time at zero $127$. This explains why the first $100$ zeros gave no exception.

We computed both sides of the proposition for the first $5000$ zeros, up to $\gamma=5447.9$. They agree in all of them. The law holds for $4638$ and fails for $362$. Table~\ref{tab:side} gives the zeros among the first $300$ that move to the left. They are few, and most of them are failures of the law. The displacements to the left were confirmed with the levels of the operator, for $k=3$ with one wave, $\epsilon=2\times10^{-4}$ and the zeros $213$ and $289$. The relation is not exact, because the sum over $m$ has a phase: three to seven of the seven failures still move to the right, and for $x=0.1$ zero $290$ moves to the left although the law holds.

\begin{table}[ht]\centering\small
\caption{Zeros among the first $300$ that move to the left, to second order. The law of Gram fails for the zeros $127$, $136$, $196$, $213$, $233$, $256$ and $289$.}\label{tab:side}
\begin{tabular}{@{}rl@{}}\toprule
$x$ & zeros that move to the left\\\midrule
$0.1$ & $290$\\
$0.3$ & none\\
$1.0$ & $213$, $289$\\
$2.0$ & $136$, $213$, $233$, $289$\\
$3.0$ & $213$, $289$\\
\bottomrule
\end{tabular}
\end{table}

The preference for the right is then a property of low zeros. The law of Gram fails for $7$ of the first $300$ zeros and for $362$ of the first $5000$, and it is known to fail for a positive proportion of its intervals \cite{Trudgian}. We expect the preference to weaken with the height.

If a mode is zero modulo $2\pi k$, the groups of levels move at first order in $\delta$, and the displacement is linear in the field. With $k=3$ and the mode $(3,0)$, which was the eighth field of the first computation, $47$ of $100$ zeros moved to the right.

\begin{figure}[ht]\centering
\includegraphics[width=.95\textwidth]{p13_fig3.png}
\caption{Left: displacement of the first zero over $\epsilon^2$ against $x$, and the law for slow fields. Right: displacement of the first $300$ zeros over $\epsilon^2\gamma^2$ for $x=1$.}\label{fig:three}
\end{figure}

\section{What this says about discretization}
A discretization with equal steps hides some frequencies completely, and they do not depend on the size of the step. To make the steps unequal reveals them. The cost of the change is second order in the irregularity, and it depends on how fast the steps change from place to place. Steps that change slowly hide the same frequencies as equal steps.

\section{Limits}
\begin{enumerate}\setlength{\itemsep}{1pt}
\item $Z$ is not $\zeta$ when the field varies. Nothing here concerns the position of the zeros of $\zeta$. The computations use the first $5000$, which are simple and on the line.
\item Theorem~\ref{thm:second} is an expansion to second order for each zero, with no bound on the rest. Equation \eqref{eq:slow} exchanges an expansion and a sum without proof.
\item Theorem~\ref{thm:uniform} holds for any equally spaced levels. The flux is an example in which they occur and can be deformed.
\item The particle is free apart from the field. No measurement is proposed.
\item The proofs and the programs have not been checked by a second person.
\end{enumerate}

\section*{Code availability}
The code is available on request from the author at \href{mailto:pedrocaceres@pedrocaceres.ai}{pedrocaceres@pedrocaceres.ai}.

\section*{Use of AI tools}
The derivations, computations, code and drafting were carried out with the assistance of Claude (Anthropic; model Opus 5.6). The author proposed that the zeros of the zeta function have a role in the discretization of a flux, directed the work and is responsible for the content.

\end{document}